\documentclass[10pt,a4paper]{article}
\usepackage[left=22mm,right=22mm,top=19.5mm,bottom=19mm,headheight=19.5pt,
  headsep=17pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathpazo}
\usepackage[scaled=1.02]{helvet}
\usepackage{microtype}
\usepackage{graphicx,booktabs,array,xcolor,fancyhdr}
\usepackage[unicode,bookmarksopen=true,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{172C36}
\definecolor{muted}{HTML}{4B6472}
\definecolor{accent}{HTML}{006862}
\definecolor{rulegray}{HTML}{C5D4D9}
\hypersetup{pdftitle={A counterexample to Grünbaum’s conjecture on nonconvex parallelohedra},
  pdfauthor={Adam Henriksson},
  pdfsubject={Lattice tiles, groupings of faces, pathwidth and translated pairs},
  pdfkeywords={polyhedral tilings, parallelohedra, graph minors, pathwidth, Lean 4},
  colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,pdfdisplaydoctitle}

\newcommand{\running}{\sffamily\fontsize{8.95}{10}\selectfont\color{muted}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[R]{\running\thepage}\renewcommand{\headrule}{}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-7pt}{3pt}{\normalfont\fontsize{16.7}{18.8}\selectfont\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-6pt}{2.4pt}{\normalfont\fontsize{13.25}{15}\selectfont\bfseries}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\hspace{.48em}}
\makeatother
\newcommand{\body}{\fontsize{11.60}{14.6}\selectfont}
\newcommand{\intro}[1]{\textbf{#1.}\enspace}
\newcommand{\anchor}[2][12pt]{\leavevmode\raisebox{#1}[0pt][0pt]{\hypertarget{#2}{}}}
\newcommand{\claim}[3]{\par\begingroup\leftskip=13pt\rightskip=11pt
  \fontsize{11.90}{15.15}\selectfont\anchor{#1#2}\intro{#1 #2}#3\par\endgroup}
\newcommand{\proof}{\emph{Proof.}\enspace}
\newcommand{\done}{\unskip\nobreak\hspace{.45em}{\sffamily\color{muted}\(\square\)}}
\newcommand{\hd}[1]{{\sffamily\fontsize{9.0}{10.2}\selectfont\bfseries\color{accent}#1}}
\newcommand{\tbl}{\fontsize{10.20}{12.35}\selectfont\renewcommand{\arraystretch}{1.19}}
\newcommand{\capline}[2]{\par\begingroup\raggedright\sffamily\fontsize{9.25}{11.35}\selectfont
  \leavevmode\color{muted}\textbf{#1.}\enspace #2\par\endgroup}
\newcommand{\ctr}[1]{\par\begingroup\centering #1\par\endgroup\nopagebreak}
\newcommand{\code}[1]{\mbox{\texttt{#1}}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\sq}[1]{\lVert #1\rVert_\infty}
\newcommand{\sect}[1]{\hyperref[#1]{Section~\ref*{#1}}}
\newcommand{\app}[1]{\hyperref[#1]{Appendix~\ref*{#1}}}
\newcommand{\refto}[2]{\hyperlink{#1#2}{#1~#2}}
\newcommand{\bs}[1]{\hyperlink{bib-#1}{[#1]}}
\newcommand{\br}[2]{\hyperlink{bib-#1}{[#1, #2]}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\entry}[2]{\par\noindent\hangindent=32pt\hangafter=1
  \makebox[32pt][l]{\hypertarget{bib-#1}{\color{accent}\sffamily\bfseries [#1]}}#2\par}
\begin{document}
\color{ink}\body
\lefthyphenmin=3 \righthyphenmin=3 \hyphenpenalty=480
\hyphenation{homeo-mor-phism homeo-mor-phisms tetra-he-dron tetra-he-dra Section Appendix Theorem Proposition Lemma}
\thispagestyle{first}
\pdfbookmark[1]{Abstract}{abstract}
{\fontsize{23.6}{27.5}\selectfont A counterexample to Grünbaum’s\\conjecture on nonconvex parallelohedra\par}
{\sffamily\fontsize{10.7}{13.5}\selectfont\color{muted}Adam Henriksson\quad
  \textperiodcentered\quad First version 20 November 2026\quad\textperiodcentered\quad Revised 25 December 2026\par}
\vspace{4pt}
{\leftskip=13pt\rightskip=12pt\fontsize{11.10}{13.80}\selectfont
\intro{Abstract}Grünbaum conjectured that the faces of every sphere-like parallelohedron with
no two coplanar faces can be grouped into pairs of translated patches whose incidences reproduce
one of Fedorov's five convex types. We construct a nonconvex lattice tile with 14 integer vertices
and 13 faces in distinct planes for which no such grouping exists, even if we drop the pairing
requirement. The twelve tetrahedra of the tile form a chain, forcing the edge
graph of any such grouping to have pathwidth at most three. The edge graph of each convex
type contains the cube graph as a minor, and the cube graph has pathwidth four. A second
counterexample has 38 triangular faces in distinct planes. For a third tile, the minimum
number of translated pairs of patches is exactly 20. The proofs of these results have been
verified in Lean~4.\par}
\section{Introduction}\label{grouping}
A \emph{parallelohedron} is a polyhedron whose translates cover space with disjoint interiors.
Following Grünbaum, we allow nonconvex polyhedra. If the translation vectors form a full-rank
lattice, we call the solid a \emph{lattice tile}. Fedorov \bs{F} classified convex lattice tiles
in three dimensions into five combinatorial types \bs{Al}, \br{G2}{Fig.~1}. They are the parallelepiped,
the hexagonal prism, the rhombic dodecahedron, the elongated dodecahedron and the truncated
octahedron. By the results of Venkov \bs{Ve} and McMullen \bs{Mc}, the same classification
applies to all convex bodies that tile space by translations.

Nonconvex tiles can have arbitrarily many faces, as Smith \bs{Sm} noted in 1953. Can one group
the faces into larger patches so that one of the five types reappears? Grünbaum \bs{G1},
\bs{G2} conjectured that this is possible for sphere-like parallelohedra with no two coplanar
faces. Here sphere-like means that the boundary is homeomorphic to a sphere.

A \emph{face} is a maximal planar polygonal disk on the boundary of the solid. A \emph{patch}
is a connected union of whole faces. We partition the set of faces, so two patches may share
boundary points. A partition has \emph{Fedorov type} if its patches are the closed two-dimensional
cells of a regular cell complex isomorphic to the boundary complex of one of the five models in
\sect{models}. The edges of this complex are arcs along which patches meet. Their endpoints are
its vertices. For a convex lattice tile, each face can serve as a patch.

\claim{Theorem}{1}{There exists a nonconvex polyhedral \mbox{3-ball} \(K\) with
14 integer vertices, 25 edges and 13 faces in distinct planes such that
\(K\) tiles \(\R^3\) by \(2\Z\times\Z\times\Z\) and no partition of its boundary
into patches has Fedorov type.}

\ctr{\anchor[165pt]{Figure1}\includegraphics[width=.93\linewidth]{integer-tile.png}}
\capline{Figure 1}{Two views of \(K\), differing by \(180^\circ\) in azimuth. Hidden edges are dashed.
\refto{Table}{1} gives the coordinates.}

Fedorov \br{F}{\S83} gave examples of concave tiles and asserted without proof that his
deduction extended to them. Grünbaum \br{G1}{remark~(i)} pointed out a flaw in this assertion.
In the plane, Beauquier and Nivat \bs{BN} proved that the boundary of a polyomino that tiles
by translations splits into two or three pairs of translated arcs, as for a parallelogram or a
centrally symmetric hexagon. In three dimensions, Gambini and Vuillon \br{GV1}{p.~2}, \bs{GV2}
constructed lattice polycubes with arbitrarily many neighbours. Their count concerns contacts
in a given tiling. Grünbaum's conjecture allows any grouping of whole faces, regardless of how
neighbouring tiles meet.

The order in which the twelve tetrahedra of \(K\) fit together gives a path decomposition
of width three for the graph formed by their vertices and edges. The edge graph of any
grouping with the cell structure of a convex polyhedron is a minor of this graph, so it too
has pathwidth at most three (\refto{Lemma}{1}). Each of the five convex models,
however, has the cube graph as a minor (\refto{Lemma}{2}), and the cube graph has pathwidth
four \bs{CK}.

Grünbaum \br{G1}{Fig.~15} illustrated a parallelohedron with triangular faces.
The counterexample in \sect{triangles} also has only triangular faces, all in distinct
planes. This removes any ambiguity about merging coplanar triangles. In \sect{cross}
we drop the restriction on the cell complex and ask how few translated pairs can form a partition of the
faces. For a deformed semicross with 2,368 faces the answer is twenty. The
\hyperref[formal]{formal verification} section describes the finite computations and their
role in the proofs.

\subsection{Grünbaum's conjecture}\label{paired}
In the formulation of Grünbaum \br{G1}{remark~(iii)}, \br{G2}{pp.~105--106}, a sphere-like
polyhedron with no two coplanar faces tiles space by translations if and only if its boundary
admits a partition of Fedorov type in which the patches occur in translated pairs.
\refto{Theorem}{1} disproves necessity even when the pairing requirement is dropped.

The examples accompanying the conjecture in \bs{G1} all have congruent rhombic faces.
In remark~(iv), Grünbaum asks for an extension to other polyhedra. Our counterexamples
address the conjecture as stated and leave open whether the condition is necessary in the
special case of congruent rhombi.

A \emph{translated pairing} of the boundary is a partition of
the faces into nonempty patches \(P_1^-,P_1^+,\ldots,P_r^-,P_r^+\) such that
\(P_j^+=P_j^-+t_j\) for some vectors \(t_j\in\R^3\). We do not ask that the vectors \(t_j\)
belong to a lattice by which the solid tiles, nor that the patches form a particular cell
complex.

\intro{Parity}Suppose that the faces lie in distinct planes. In any translated pairing,
translation by \(t_j\) maps the faces in \(P_j^-\) bijectively onto those in \(P_j^+\).
In particular, the number of faces is even.

Indeed, let \(A\) be a face in \(P_j^-\). The faces in \(P_j^+\) cover \(A+t_j\). Those outside
its plane meet that plane in subsets of finitely many lines. The complement of these lines is
dense in \(A+t_j\), so there must be a face \(B\) in the same plane. It is unique and closed,
hence contains \(A+t_j\). Applying the argument to \(B-t_j\) gives the reverse inclusion, since
\(A\) is the only face in its plane. Thus \(B=A+t_j\).

\subsection*{An example with three cubes}
Let \(e_1,e_2,e_3\) denote the standard basis vectors. Let \(H\) be the union of the three
unit cubes \mbox{\(c+[0,1]^3\)} with \(c=0,e_1,e_2\). This is the smallest of the L-shaped lattice tiles
in \br{GV1}{Thm.~3.1}. The three lower corners represent the three residues of \(x+2y\)
modulo~3, so \(H\) tiles by the lattice of integer points with \(x+2y\equiv0\pmod 3\).

The eight faces of \(H\) lie in the planes \(x=0,1,2\), \(y=0,1,2\) and \(z=0,1\). The face
in \(x=0\) is a \(2\times1\) rectangle. Both parallel faces, in \(x=1\) and \(x=2\), are unit
squares. The rectangle has no translated mate, so the preceding argument rules out a translated
pairing. Thus \(H\) alone disproves necessity in the stated conjecture. Grünbaum
\br{G2}{pp.~105--106} observed a similar failure for semicrosses. These have coplanar boundary squares and fall outside
the stated hypotheses.

Dropping the pairing requirement distinguishes \(H\) from \(K\). The eight faces of \(H\)
have the cell structure of a hexagonal prism. In \refto{Figure}{2}, map each triangle on the
left affinely onto its counterpart on the right, matching the labelled vertices and the two
interior points. These maps agree on shared edges and give a homeomorphism from the hexagon
onto the L-shaped base of \(H\). Extending the map without changing the height carries the
prism face by face onto \(H\).

\ctr{\anchor[125pt]{Figure2}\includegraphics[width=.69\linewidth]{prism-map.pdf}}
\capline{Figure 2}{The hexagon \([0,2]^2\cap\{|x-y|\leq1\}\) and the L-shaped base of \(H\). Both are
divided into six triangles from an interior point, which is \((1,1)\) on the left and \((1/2,1/2)\) on
the right. The vertex \(D\) becomes the re-entrant corner.}

\subsection*{A rhombic example}
Senechal and Taylor \br{ST}{Fig.~14} describe a parallelohedron obtained by indenting a rhombic
triacontahedron at four alternating corners of an inscribed cube. Its thirty rhombi can be
grouped into seven translated pairs of patches of truncated octahedral type.

At each of the eight corners of the cube, three rhombi of the convex triacontahedron meet and form a
disk bounded by six edges. The eight disks and the six remaining rhombi have the incidences of the
eight hexagons and the six squares of a truncated octahedron. The three rhombi at a corner are also
three of the six faces of a rhombohedron, and to indent the corner means to replace them by the other
three faces. This does not change the six boundary edges of the disk, so the indented solid has the
same incidences. Of two opposite corners exactly one is indented. The new disk at this corner is
obtained from the old one by the point reflection in the centre of the rhombohedron, and the old one
from the disk at the opposite corner by the point reflection in the centre of the triacontahedron.
Since the composition of two point reflections is a translation, the disks at the two corners are
translates of each other. The same holds for opposite rhombi among the remaining six, because a
rhombus is centrally symmetric.

Grünbaum \br{G1}{remark~(iii)(d)} had asserted that no indented rhombic triacontahedron
satisfies his condition or tiles by translations. The example above does both. Lalvani's
patent \br{La}{Figs.~4E and~4F} gives earlier examples of tilings by nonconvex rhombic
triacontahedra.

\clearpage
\section{The integer tile}\label{integer}
We use the triangulation of space that goes back to Freudenthal \bs{Fr} and Kuhn \bs{Ku}. For an
integer point \(c\) and an ordering \(\sigma\) of the three coordinate directions, start at \(c\)
and take one unit step in each direction, in the order \(\sigma\). This path visits four integer
points, and we let \(T(c,\sigma)\) be the closed tetrahedron with these points as vertices. For
example, \(T(0,xyz)\) has the vertices \((0,0,0)\), \((1,0,0)\), \((1,1,0)\) and \((1,1,1)\), and
it consists of the points with \mbox{\(1\geq x\geq y\geq z\geq0\)}. The six orderings divide the
unit cube based at \(c\) into six tetrahedra, and the divisions of neighbouring cubes agree on
their common square, so the tetrahedra \(T(c,\sigma)\) triangulate space. We call this
triangulation the \emph{grid} and speak of grid vertices, grid edges and grid tetrahedra. Let
\(K\) be the union of the twelve grid tetrahedra in \refto{Table}{1}.

\ctr{\anchor{Table1}\tbl\begin{tabular*}{.82\linewidth}{@{\extracolsep{\fill}}rllrll@{}}
\hd{\(i\)}&\hd{Lower corner \(c\)}&\hd{Order \(\sigma\)}&\hd{\(i\)}&\hd{Lower corner \(c\)}&\hd{Order \(\sigma\)}\\ \midrule
1 & \((0,0,0)\)& \(xyz\)& 7 & \((2,1,0)\)& \(zyx\)\\
2 & \((1,0,0)\)& \(yzx\)& 8 & \((2,1,0)\)& \(zxy\)\\
3 & \((1,1,0)\)& \(zxy\)& 9 & \((2,1,0)\)& \(xzy\)\\
4 & \((1,1,1)\)& \(xyz\)&10 & \((3,1,0)\)& \(zyx\)\\
5 & \((2,1,1)\)& \(yzx\)&11 & \((3,1,1)\)& \(yxz\)\\
6 & \((2,1,1)\)& \(yxz\)&12 & \((3,2,1)\)& \(xzy\)\\ \bottomrule
\end{tabular*}}
\capline{Table 1}{The twelve tetrahedra \(T(c,\sigma)\) that form \(K\), in the order in which they are attached.}

\intro{Tiling}Let \(L=2\Z\times\Z\times\Z\). Up to translation by \(L\), a grid tetrahedron
\(T(c,\sigma)\) is determined by \(\sigma\) and by the parity of the first coordinate of \(c\).
This gives twelve classes, and each of them occurs exactly once in \refto{Table}{1}. Hence the
translates of \(K\) by \(L\) cover space, and each grid tetrahedron belongs to exactly one of
them. The interiors of two translates are disjoint, since otherwise their intersection would
contain an interior point of some grid tetrahedron, which would then belong to both.

\intro{Topology}Consider the tetrahedra in the order of \refto{Table}{1}. Each one after the first
has exactly three vertices in common with the union of the preceding ones. These three vertices
belong to the immediately preceding tetrahedron, and no other earlier tetrahedron contains all
three. We call a finite sequence of grid tetrahedra with these properties a \emph{chain}. Since
two simplices of the grid meet in a common face or not at all, each new tetrahedron of a chain is
attached to the preceding ones along exactly one triangle, and this triangle lies on their
boundary. Such an attachment turns a ball into a ball (\app{attachment} gives an explicit
homeomorphism), so \(K\) is a \mbox{3-ball}, that is, homeomorphic to a closed ball.

The triangulation of \(K\) has \(4+11=15\) grid vertices. At each attachment the relative
interior of the shared triangle becomes interior to the union. Its three edges remain on the
boundary, now incident to the new triangles. Each step thus replaces one boundary triangle
by three, leaving \(4+2\cdot11=26\) triangles on the boundary of \(K\).

\intro{Faces}\refto{Table}{2} groups the 26 boundary triangles by plane. In each plane they
can be ordered so that each triangle after the first meets the preceding union in a single
boundary edge. They therefore form a polygonal disk. To see that these thirteen disks are
maximal, take any planar polygonal disk in the boundary. Triangles in planes other
than its own meet its plane in subsets of finitely many lines. The complement of those lines
is dense in the disk, so the closed union of triangles in its own plane must contain the whole
disk. The thirteen disks are therefore exactly the faces of \(K\).

\ctr{\anchor{Table2}\tbl\begin{tabular*}{.76\linewidth}{@{\extracolsep{\fill}}lll@{}}
\hd{Linear form}&\hd{Plane offsets}&\hd{Triangles per face}\\ \midrule
\(x\)& \(2,4\)& \(1,1\)\\
\(y\)& \(1,2\)& \(2,2\)\\
\(z\)& \(0,1\)& \(1,1\)\\
\(x-y\)& \(0,1,2\)& \(3,1,2\)\\
\(x-z\)& \(1,2\)& \(2,2\)\\
\(y-z\)& \(0,1\)& \(4,4\)\\ \bottomrule
\end{tabular*}}
\capline{Table 2}{The planes of the thirteen faces of \(K\), and the number of triangles in each face in the
same order. For example, the faces in the planes \(x-y=0\), \(1\) and \(2\) consist of 3, 1 and 2 triangles.
The numbers sum to 26.}

\intro{Vertices and edges}The vertices of \(K\) are the points that belong to at least three faces,
and there are exactly 14 of them. There are exactly 25 pairs of faces with more than one point in
common. The faces of each such pair meet in a straight segment whose endpoints are vertices and
which contains no other vertex. These segments are the edges of \(K\), and
\mbox{\(14-25+13=2\)}, in agreement with Euler's formula. Of the 15 grid vertices only \((1,1,1)\)
is not a vertex of \(K\), because it lies inside the edge from \(0\) to \((2,2,2)\). At \((2,1,1)\)
six faces meet, although the boundary of the face in the plane \(y-z=0\) passes straight through
this point.

\intro{Nonconvexity}The points \(0\) and \((3,1,0)\) belong to \(K\), but their midpoint
\((3/2,1/2,0)\) does not. It lies inside the grid edge from \((1,0,0)\) to \((2,1,0)\), so it
belongs only to grid tetrahedra that contain this edge, and none of these occurs in
\refto{Table}{1}. Hence \(K\) is not convex. Finally, the thirteen faces of \(K\) lie in distinct
planes and their number is odd, so by the parity argument in \sect{paired} the boundary of \(K\)
has no translated pairing.

\section{The obstruction}\label{obstruction}
We now show that the boundary of \(K\) has no partition of Fedorov type. The argument uses two
notions from graph theory.

A \emph{path decomposition} of a graph is a finite sequence of sets of vertices, called
\emph{bags}, such that every vertex lies in at least one bag, the bags that contain a given vertex
are consecutive, and the two ends of every edge lie in a common bag. Its width is the size of the
largest bag minus one, and the \emph{pathwidth} of the graph is the smallest width of a path
decomposition. The notion was introduced by Robertson and Seymour \bs{RS}. For example, a path with
at least two vertices has pathwidth one, since its edges, taken in order, can serve as bags.

A graph \(H\) is a \emph{minor} of a graph \(G\) if \(G\) contains disjoint, nonempty and connected
sets of vertices, called \emph{branch sets}, one for each vertex of \(H\), such that the branch sets
of adjacent vertices of \(H\) are joined by an edge of \(G\). The pathwidth of a minor is at most
the pathwidth of the graph \br{Bo}{Lemma~16}. Indeed, in a path decomposition of \(G\) we can
replace the vertices of each branch set by the corresponding vertex of \(H\) and leave out the
vertices of \(G\) that lie in no branch set. Since a branch set is connected, the bags that meet it
are consecutive, and since the branch sets are disjoint, no bag becomes larger.

\subsection{The edge graph of a grouping}\label{intervals}
\claim{Lemma}{1}{Let a solid be the union of a chain of grid tetrahedra as in \sect{integer}, or the
image of such a union under a homeomorphism of space, and suppose that each of its faces is a union of
boundary triangles of the chain, or of their images. If a partition of the faces into patches has the
cell structure of a convex 3-polytope, then the graph formed by its vertices and edge arcs has pathwidth
at most three.}

\proof Let \(G\) be the graph formed by the vertices and edges of the tetrahedra in the chain.
We first locate the edge arcs of the partition in \(G\).

In a convex 3-polytope every edge lies in two facets and every vertex in at least three
\br{Zi}{Ch.~2}. Hence every point on an edge arc of the partition lies in at least two different
patches, and every vertex lies in at least three. Moreover, the closed edge arcs meet only in common
endpoints, so they form a copy of the edge graph of the polytope on the boundary. Only these incidence properties are needed. The argument works even for
disconnected unions of faces.

After undoing the homeomorphism we may assume that the solid is the union of the chain itself. A point that
lies in two different patches lies on two different boundary triangles, and two triangles of the
grid have at most an edge in common. The edge arcs therefore run along grid edges. A point that lies
in three different patches must be a grid vertex, because an interior point of a grid edge lies on
at most two boundary triangles. So the vertices of the partition are grid vertices, and each edge
arc follows a path of grid edges from one of them to another.

For a path decomposition of \(G\), take the four vertices of each tetrahedron as a bag, in
the order of the chain. If a vertex of a
new tetrahedron has occurred before, it also belongs to the immediately preceding tetrahedron.
Hence the bags that contain a given grid vertex are consecutive, and the two ends of each edge of \(G\) lie in a common bag. This decomposition has width three.

It remains to pass to the graph of the partition. We assign each edge arc, without its endpoints, to
one of its two endpoints. For a vertex \(v\) of the partition let \(B_v\) consist of \(v\) and all grid
vertices on the open arcs assigned to \(v\). The sets \(B_v\) are disjoint, and each of them is connected
by grid edges, because successive grid vertices on an arc are joined by a grid edge. If \(u\) and \(v\)
are adjacent, say by an arc assigned to \(u\), then the last grid edge of this arc joins a vertex in
\(B_u\) to \(v\). Thus the \(B_v\) are branch sets for a minor of \(G\) isomorphic to the
graph of the partition. Its pathwidth is at most three.\done

\subsection{The pathwidth of the cube}\label{cube}
Let \(Q_3\) be the graph of the cube. Its vertices are the eight words of three bits, and two of
them are adjacent if they differ in exactly one bit. This graph has pathwidth four, which is a
special case of the results of Chandran and Kavitha \bs{CK} on hypercubes. We include a short proof.

We first note that in any set \(S\) of five vertices at least four have a neighbour outside \(S\).
Otherwise \(S\) would contain two vertices together with all their neighbours. A vertex and its three
neighbours form a set of four elements, and two such sets that belong to different vertices have at
most two elements in common, so \(S\) would have at least six elements.

Now take a path decomposition of \(Q_3\) and order the eight vertices by the first bag in which they
occur, breaking ties arbitrarily. Let \(S\) consist of the first five. At least four of them have a
neighbour outside \(S\), and this neighbour does not occur before the sixth vertex does. Since the two
ends of an edge lie in a common bag, these four vertices are still present in the first bag that
contains the sixth vertex. This bag therefore has at least five elements, and the width is at least
four. \refto{Figure}{3} shows a path decomposition of width four, so the pathwidth is exactly four.

\ctr{\anchor[118pt]{Figure3}\includegraphics[width=.78\linewidth]{cube-pathwidth.pdf}}
\capline{Figure 3}{A path decomposition of \(Q_3\) with eight bags. On the right, a dot in the row of a vertex
and the column of a bag means that the vertex lies in the bag. The five vertices of bag~6 are filled on the
left. Any two neighbours occur together in at least one column.}

\subsection{Cube minors in the five types}\label{models}
For each type we use a zonotope with generators \(G=(g_1,\ldots,g_m)\), defined by
\[
  Z(G)=\operatorname{conv}\Big\{\sum_{i=1}^{m}\varepsilon_i g_i
          \ \Big|\ \varepsilon_i\in\{0,1\}\Big\}
       =\sum_{i=1}^{m}[0,g_i],
\]
where the right-hand side is a Minkowski sum. The lists in \refto{Table}{3} use the notation
\[
\begin{aligned}
 D&=\big((1,1,1),(1,1,-1),(1,-1,1),(-1,1,1)\big),\\
 T&=\big((1,1,0),(1,-1,0),(1,0,1),(1,0,-1),(0,1,1),(0,1,-1)\big).
\end{aligned}
\]
The vectors in \(D\) point along the four space diagonals of a cube. Those in \(T\) represent
the six directions of its face diagonals. One model per type suffices because the edge graph is
determined up to isomorphism by the combinatorial type.

\ctr{\anchor{Table3}\tbl\begin{tabular*}{.985\linewidth}{@{\extracolsep{\fill}}lll@{}}
\hd{Convex model}&\hd{Generators \(G\)}&\hd{Sizes of the eight branch sets}\\ \midrule
Parallelepiped & \(e_1,e_2,e_3\) & \(1,1,1,1,1,1,1,1\)\\
Hexagonal prism & \(e_1,e_2,e_1+e_2,e_3\) & \(1,1,2,2,2,2,1,1\)\\
Rhombic dodecahedron & \(D\) & \(2,2,2,1,1,2,2,2\)\\
Elongated dodecahedron & \(D\) followed by \(e_3\) & \(3,3,2,1,1,2,3,3\)\\
Truncated octahedron & \(T\) & \(5,1,3,3,3,3,1,5\)\\ \bottomrule
\end{tabular*}}
\capline{Table 3}{Generators of the five convex models, and the sizes of the branch sets in the proof of
\refto{Lemma}{2}. The branch sets are listed in the order \(000,001,\ldots,111\), where the three bits are the
signs at the three chosen generators, with 0 for minus and 1 for plus.}

\claim{Lemma}{2}{Every graph isomorphic to the edge graph of one
of the five models in \refto{Table}{3} contains \(Q_3\) as a minor.}

\proof Let \(Z(G)\) be one of the five models. We choose three linearly independent generators,
namely the first, second and fourth for the prism, where the third is the sum of the first two, and
the first three for the other models. Let \(w\) be a vector with \(w\cdot g_i\neq0\) for all \(i\).
On \(Z(G)\) the linear function given by \(w\) attains its maximum only at the vertex
\(\sum_{w\cdot g_i>0}g_i\). Every vertex of \(Z(G)\) is obtained in this way, and it determines the signs
of all the numbers \(w\cdot g_i\). We put two vertices into the same group if these signs agree at the
three chosen generators. This gives eight groups, whose sizes are listed in \refto{Table}{3}. We claim that they are
the branch sets of a cube minor.

The planes \(w\cdot g_i=0\) divide the space of all \(w\) into open cones, called chambers, and
vectors in the same chamber give the same vertex. The three planes that belong to the chosen
generators divide the space into eight larger open cones, one for each group. Two chambers inside the
same large cone can be joined by a path in this cone that crosses the remaining planes one at a time.
At a crossing \(w\cdot g_i=0\) holds for exactly one \(i\), so the maximum is attained along an edge
of \(Z(G)\), and this edge joins the vertices that belong to the two sides. Hence each group is
connected. Similarly, two large cones whose signs differ at just one of the three generators have a
common wall. If we cross this wall at a point that lies on none of the other planes, we obtain an
edge between the two groups. This proves the claim for \(Z(G)\), and it carries over to every graph
isomorphic to its edge graph.\done

The proof uses the well-known correspondence between the vertices and edges of a zonotope and the
chambers and walls of an arrangement of planes \br{Zi}{Thm.~7.16}. Knauer and Marc \br{KM}{Prop.~4.4} describe in greater generality how deleting planes
from an arrangement gives a graph minor.

\intro{Proof of Theorem 1}By \sect{integer}, \(K\) is a nonconvex polyhedral \mbox{3-ball} with 14 integer
vertices, 25 edges and 13 faces in distinct planes, and it tiles by \(2\Z\times\Z\times\Z\). Suppose
that a partition of its boundary into patches has Fedorov type. By \refto{Lemma}{1} the graph of its
vertices and edge arcs has pathwidth at most three. By \refto{Lemma}{2} this graph has \(Q_3\) as a
minor, so \(Q_3\) also has pathwidth at most three. This contradicts \sect{cube}.\done

\section{A tile with 38 triangular faces}\label{triangles}
Some of the faces of \(K\) consist of several grid triangles. One may therefore ask whether
\refto{Theorem}{1} depends on the convention that coplanar triangles are merged into one face. The next
tile shows that it does not, because all its faces are triangles in distinct planes.

\claim{Proposition}{1}{There is a nonconvex rational polyhedral \mbox{3-ball}
with 21 vertices and 38 triangular faces in distinct planes. It tiles by
the kernel of \(x+2y+2z\) modulo~3 on \(\Z^3\), and no partition of its boundary into patches has
Fedorov type.}

\proof Let \(P\) be the union of the six tetrahedra in \refto{Table}{4}. With \(w=(1,1,2)\) we put
\mbox{\(U=P\cup(P+w)\cup(P+2w)\)}, and we call \(P\), \(P+w\) and \(P+2w\) the blocks of \(U\). Let
\mbox{\(r(x,y,z)=x+2y+2z\bmod 3\)} and \(L'=\ker r\). Up to translation by \(L'\), a grid tetrahedron
\(T(c,\sigma)\) is determined by \(\sigma\) and \(r(c)\), which gives eighteen classes. Each
\(\sigma\) occurs once in a block, and \(r(w)=1\), so the eighteen tetrahedra of \(U\) represent every
class exactly once. As in \sect{integer}, it follows that \(U\) tiles by \(L'\).

\ctr{\anchor{Table4}\tbl\begin{tabular*}{.86\linewidth}{@{\extracolsep{\fill}}rllrll@{}}
\hd{\(i\)}&\hd{Lower corner \(c\)}&\hd{Order \(\sigma\)}&\hd{\(i\)}&\hd{Lower corner \(c\)}&\hd{Order \(\sigma\)}\\ \midrule
1 & \((-1,-1,-2)\)& \(xzy\)&4 & \((0,-1,-1)\)& \(yzx\)\\
2 & \((0,-1,-2)\)& \(zyx\)&5 & \((0,0,-1)\)& \(zxy\)\\
3 & \((0,-1,-1)\)& \(yxz\)&6 & \((0,0,0)\)& \(xyz\)\\ \bottomrule
\end{tabular*}}
\capline{Table 4}{The six tetrahedra of the block \(P\). The other twelve tetrahedra of \(U\) are their translates
by \(w\) and by \(2w\), taken in the same order.}

In this order, one block after the other, the eighteen tetrahedra form a chain in the sense of
\sect{integer}. For example, the last tetrahedron of the first block and the first tetrahedron of the
second block have the triangle with vertices \(0\), \((1,0,0)\) and \((1,1,1)\) in common.
Consequently \(U\) is a \mbox{3-ball} with \(4+2\cdot17=38\) boundary triangles.

\subsection*{Deforming the grid}
To separate the planes of the boundary triangles, we move the grid vertices slightly and
interpolate the displacements affinely on each tetrahedron. We use the same construction
in \sect{cross}. For a grid vertex \(v\) and a point \(x\), put \(a=x-v\) and define
\[
  \lambda_v(x)=\max\{0,\,1-\max(0,a_1,a_2,a_3)+\min(0,a_1,a_2,a_3)\}.
\]
On the tetrahedron \(T(0,xyz)\), the functions \(\lambda_v\) of its four vertices are \(1-x_1\),
\(x_1-x_2\), \(x_2-x_3\) and \(x_3\), in the order of the steps. These are the barycentric
coordinates, and all other \(\lambda_v\) vanish there. By translating and permuting the coordinates we
get the same for every grid tetrahedron. Thus \(\lambda_v\) is the continuous function that is affine on each grid tetrahedron,
takes the value 1 at \(v\) and vanishes at all other grid vertices. Each \(\lambda_v\) is 2-Lipschitz in the
maximum norm.

We now give each grid vertex \(v\) a displacement \(D(v)\) with \(\sq{D(v)}\leq 1/32\). Let
\(u(x)=\sum_v\lambda_v(x)D(v)\) and \(F(x)=x+u(x)\). For two points \(x\) and \(y\), at most eight of
the functions \(\lambda_v\) are nonzero at \(x\) or at \(y\), so
\[
  \sq{u(x)-u(y)}\leq 8\cdot 2\cdot\tfrac1{32}\,\sq{x-y}
  =\tfrac12\sq{x-y}.
\]
For every \(y\) the map \(x\mapsto y-u(x)\) is therefore a contraction, and its unique fixed point is
the unique solution of \(F(x)=y\). The inverse of \(F\) is continuous, since the estimate also gives
\(\sq{x-y}\leq 2\sq{F(x)-F(y)}\). Thus \(F\) is a homeomorphism of space that is affine on each grid
tetrahedron. If \(D\) is periodic under a lattice, then \(F\) commutes with the translations of this
lattice.

\intro{The rational example}Let \(D(v)=d_{r(v)}/1000\) with \(d_0=0\), \(d_1=(1,2,3)\) and
\mbox{\(d_2=(5,7,13)\)}. These displacements satisfy the bound and are periodic
under \(L'\), so \(F(U)\) is again a \mbox{3-ball} that tiles by \(L'\). Its 38 triangles lie in distinct planes.
To check this, multiply all vertex coordinates by 1000 and compute a normal to each
triangle by taking the cross product of two edge vectors. The resulting integer normals are
nonzero. For every pair of triangles, at least one vertex of the first lies outside the plane
of the second. For instance, the boundary triangle formed by the first three
vertices of the first tetrahedron, in the order of its steps, lies in the plane
\mbox{\(X+144Y-Z=-142000\)} in the scaled coordinates.
By the argument in \sect{integer}, the 38 triangles are therefore the faces of \(F(U)\). All 21 grid
vertices of \(U\) lie on at least three boundary triangles, so their images are the vertices of
\(F(U)\).

The tile \(F(U)\) is not convex. Let \(m\) be the midpoint of \(F(-1,-1,-2)\) and \(F(0)\). The point
\(v=(-1,-1,-1)\) is not a vertex of \(U\), so \(\lambda_v\) vanishes on \(U\). Since \(F\) moves every
point by at most \(1/32\) and \(\lambda_v\) is 2-Lipschitz, \(\lambda_v\) is at most \(2/32\) on
\(F(U)\). But \(\lambda_v(m)=993/2000\), so \(m\) does not belong to \(F(U)\).

Finally, \(F(U)\) is the image of the union of a chain under a homeomorphism of space, and its faces are
the images of the boundary triangles. So \refto{Lemma}{1} applies, and a partition of Fedorov type is
excluded in the same way as in the proof of \refto{Theorem}{1}.\done

\intro{Neighbours}A nonzero vector \(\ell\in L'\) gives a contact of positive area between
\(F(U)\) and \(F(U)+\ell\) precisely when two boundary triangles of \(U\) differ by \(\ell\).
Indeed, \(F\) commutes with these translations, and distinct triangles of the grid meet in
at most an edge. Comparing the 38 vertex triples gives the following five vectors up to sign.
\[
 (1,0,1),\quad (1,1,3),\quad (2,2,3),\quad (2,3,5),\quad (3,3,6).
\]

\section{The minimum number of translated pairs}\label{cross}
\claim{Proposition}{2}{There exists a nonconvex polyhedral lattice tile homeomorphic
to a \mbox{3-ball} whose 2,368 faces lie in distinct planes and form 1,184 translated
pairs. Every translated pairing of its boundary consists of at least 20 pairs of patches.}

Smith \bs{Sm}, Ferro and Fortes \bs{FF}, O'Keeffe \bs{OK} and Ranganathan and Lord \bs{RL}
studied lattice tiles with many neighbours. Gambini and Vuillon \bs{GV1} constructed lattice
polycubes with arbitrarily many neighbours.

A pairing may use translations other than those in the tiling, so counting neighbours alone
gives no lower bound for arbitrary pairings. We construct a tile on which each face has just
one translated mate. The twenty resulting translations, counted up to sign, give both the
lower bound and a pairing attaining it.

\subsection{The semicross}
\proof We start with the union \(V\) of the unit cubes based at
\[
  0,\qquad e_3,\qquad i e_1,\quad i e_2\qquad (1\leq i\leq8).
\]
It consists of a cube with three arms of lengths 8, 8 and 1 in the directions of the axes. Such solids
are called semicrosses \bs{St}, \br{SS}{Ch.~3}. Grünbaum \br{G2}{Thm.~1} proved that every
semicross with arms of lengths \(u\), \(v\) and 1 tiles by an integer lattice. Here we can specify
the lattice directly. On the eighteen lower corners the function
\[
  h(x,y,z)=x-y+9z\bmod 18
\]
takes each residue exactly once, so \(V\) tiles by \(M=\ker(h\colon\Z^3\to\Z/18\Z)\).

Moreover, \(V\) is a \mbox{3-ball}. It is the union of three boxes with side lengths \((9,1,1)\), \((1,9,1)\)
and \((1,1,2)\), all based at the origin, and each of these contains the point \(c=(1/2,1/2,1/2)\) in its
interior. In every direction from \(c\), the distance to the boundary of \(V\) is the largest of the
three distances for the boxes, so it is positive and depends continuously on the direction. If we rescale
each of these radii to length one, we obtain a homeomorphism from \(V\) to a closed ball.

\subsection{Subdivision and deformation}
We divide each unit cube into \(4^3\) smaller cubes and triangulate these as in \sect{integer}. From now
on the side of a small cube is the unit of length, and we speak of \emph{fine coordinates}. The tile is
then \(4V\), the lattice is \(4M\), and there are \(18\cdot4^3\cdot6=6{,}912\) tetrahedra up to
translation by \(4M\). A grid vertex can be written as \(q=4a+s\) with \(a\in\Z^3\) and
\(s\in\{0,1,2,3\}^3\), and up to translation by \(4M\) it is determined by the pair \((h(a),s)\).

We deform the grid as in \sect{triangles}, with the displacements \(D(q)\) given in \app{coordinates}.
They depend only on \((h(a),s)\), so \(D\) is periodic under \(4M\), and they satisfy
\(\sq{D(q)}\leq10^{-6}<1/32\). Hence the resulting map \(F\) is a homeomorphism, and \(F(4V)\) is a
polyhedral \mbox{3-ball} that tiles by \(4M\).

This tile is not convex either. Consider the cubes at the ends of the two long arms. Their centres
are \((34,2,2)\) and \((2,34,2)\), and the midpoint of the centres is \((18,18,2)\). Every point of
\(4V\) has its first or its second coordinate at most 4, so the midpoint has distance 14 from \(4V\) in
the maximum norm. The tile and the two centres move by at most \(10^{-6}\), so the midpoint of the images
of the two centres does not belong to \(F(4V)\).

\subsection{Pairs of boundary triangles}
Neighbouring cubes of \(V\) share 17 squares in total, so \mbox{\(6\cdot18-2\cdot17=74\)} unit squares lie on
the boundary of \(V\), and each of them is divided into 32 triangles of the fine grid. The cube on the outer
side of such a square is a translate, by a vector of \(M\), of exactly one cube of \(V\), namely the one
with the same value of \(h\). The translation that takes the outer cube to this cube takes the square to
another square on the boundary, which we call its \emph{mate}. The mate of the mate is the original
square, so the 74 squares form 37 pairs.

In fine coordinates the translations between mates belong to \(4M\). They preserve the triangulation and
commute with \(F\), so the 37 pairs of squares give \(37\cdot32=1{,}184\) pairs of translated triangles on
the boundary of \(F(4V)\). We also call the two triangles of such a pair mates.

\subsection{Uniqueness of the translations}\label{forced}
We show that the 2,368 triangles are precisely the faces of \(F(4V)\) and that each triangle
is parallel only to its mate.

We take one triangle from each pair, with vertices \(A\), \(B\) and \(C\), multiply the coordinates by a
common denominator \(10^{12}\), and compute the integer normal \(n=(B-A)\times(C-A)\). In all 1,184 cases the first
component \(n_x\) is nonzero, so the triangle is not degenerate. Moreover, \(n\cdot t\ne0\) for the
translation \(t\) to its mate, so the two triangles lie in different parallel planes.

To compare the directions of the 1,184 normals, we assign to each normal the integer
\[
  \kappa(n)=\left\lfloor
     \frac{10^{18}n_x n_y}{n_x^2}\right\rfloor .
\]
This is \(10^{18}n_y/n_x\) rounded down, written with a positive denominator so that it can be computed
exactly by integer division. Parallel normals have the same value of \(\kappa\), even if they point in
opposite directions. The computation shows that the 1,184 values are all different, so triangles from
different pairs are never parallel.

It follows that the 2,368 triangles lie in distinct planes. By the argument in \sect{integer} each of
them is a face, and the only other face parallel to it is its mate. If we take every triangle as a patch
of its own, we get a translated pairing with 1,184 pairs. \refto{Table}{5} lists the translations that
occur.

\ctr{\anchor{Table5}\tbl\begin{tabular*}{.83\linewidth}{@{\extracolsep{\fill}}lrlr@{}}
\hd{Translation}&\hd{Pairs}&\hd{Translation}&\hd{Pairs}\\ \midrule
\((-9,0,1)\)&32&\((-4,5,1)\)&32\\
\((-8,1,-1)\)&32&\((-3,6,-1)\)&32\\
\((-8,1,1)\)&64&\((-3,6,1)\)&32\\
\((-7,2,-1)\)&32&\((-2,7,-1)\)&32\\
\((-7,2,1)\)&32&\((-2,7,1)\)&32\\
\((-6,3,-1)\)&32&\((-1,-1,0)\)&512\\
\((-6,3,1)\)&32&\((-1,8,-1)\)&64\\
\((-5,4,-1)\)&32&\((-1,8,1)\)&32\\
\((-5,4,1)\)&32&\((0,-9,1)\)&32\\
\((-4,5,-1)\)&32&\((0,0,-2)\)&32\\ \bottomrule
\end{tabular*}}
\capline{Table 5}{The twenty translations between mates up to sign, in units of the original cubes, and the
number of pairs of triangles for each of them. Of a vector and its negative, the lexicographically smaller one
is listed.}

For example, the cube above the one based at \(i e_1\) has \(h\)-value \(i+9\), and so does the cube based
at \((9-i)e_2\). The difference between the base points gives the eight translations \((-i,9-i,-1)\) for
\(1\leq i\leq8\). The numbers of pairs in \refto{Table}{5} sum to \(17\cdot32+2\cdot64+512=1{,}184\).

Now consider an arbitrary translated pairing, with patches \(P_j^-\) and \(P_j^+=P_j^-+t_j\). By
\sect{paired} the translation by \(t_j\) takes each face in \(P_j^-\) onto another face, which is parallel
to it and must therefore be its mate. Two different translations cannot take a nonempty bounded set to the
same set, since the set would then be invariant under their difference. Thus every face pair in \(P_j^-,P_j^+\) uses the same vector in \refto{Table}{5}, up to
sign. All twenty vectors occur, so every pairing has at least twenty pairs of patches.\done

\clearpage
\subsection{Attaining the bound}\label{sharp}
For each vector \(t\) in \refto{Table}{5}, collect the boundary squares \(S\) of \(V\) whose
mates are \(S+t\). We call them the \emph{source squares} for \(t\). Since the table lists
only one of \(t\) and \(-t\), each pair contributes exactly one source square.

Seventeen groups consist of one square each. The other three can be read off from \(h\). For \((-8,1,1)\) the two source squares
are the faces in \(y=0\) and \(z=0\) of the cube based at \((8,0,0)\). They share an edge.
For \((-1,8,-1)\) the face in \(x=1\) of the cube based at \(e_3\) shares an edge with
the face in \(z=1\) of the cube based at \(e_1\). The sixteen source squares for
\((-1,-1,0)\) form two strips
\[
 [1,9]\times\{1\}\times[0,1]\quad\text{and}\quad
 \{1\}\times[1,9]\times[0,1],
\]
which meet along the edge \(\{(1,1)\}\times[0,1]\).

Each group is connected, as is its translate. After subdivision and scaling, the homeomorphism
\(F\) preserves connectedness and commutes with translation by \(4t\) for each vector \(t\)
in \refto{Table}{5}. The images of these groups and their mates thus partition the 2,368
faces into twenty translated pairs of patches. By \refto{Proposition}{2}, this is the minimum.

\section{Concluding remarks}\label{remarks}
The obstruction in \refto{Lemma}{1} depends only on the chain of tetrahedra and the way its
boundary triangles form faces. The tiling property enters the proof of \refto{Theorem}{1} only
to establish that \(K\) is a parallelohedron. The semicross in \sect{cross} illustrates a
different obstruction. A partition of Fedorov type has at most fourteen patches, whereas a
translated pairing of this tile requires at least forty.

Two questions remain. Is Grünbaum's condition sufficient for a sphere-like polyhedron with
no two coplanar faces to tile by translations? Is it necessary when all the faces are congruent
rhombi?

\appendix
\section{The displacements of the semicross}\label{coordinates}
We use SHA-256 \bs{SH} to specify the small periodic displacements in \sect{cross}
without printing a table of 1,152 triples.

Let \(q=4a+s\) be a grid vertex in fine coordinates, with \(a\in\Z^3\) and \(s\in\{0,1,2,3\}^3\), and put
\(r=h(a)\in\{0,\ldots,17\}\). For \(k=0,1,2\) write the five integers \(r,s_1,s_2,s_3,k\) in decimal
notation, separated by single commas, as an ASCII string without spaces, leading zeros or a trailing
newline. Let \(H_k\) be the SHA-256 digest of this string, read as an unsigned big-endian integer, and define
\[
  N_k(q)=(H_k\bmod 2{,}000{,}001)-1{,}000{,}000.
\]
In coordinate \(k+1\) the vertex \(q\) is displaced by \(N_k(q)/10^{12}\) in fine coordinates, which is
\(N_k(q)/(4\cdot10^{12})\) in units of the original cubes. Multiplied by \(10^{12}\), the displaced vertex
becomes the integer point \(10^{12}q+(N_0(q),N_1(q),N_2(q))\), and these are the coordinates that are used
for the cross products in \sect{forced}.

For example, for \(q=0\) and \(k=0\) the string is \code{0,0,0,0,0}, and the three integers
\((N_0,N_1,N_2)\) at the origin are \((-408635,-727005,167416)\). Since they depend only on \(r\) and \(s\),
there are \(18\cdot4^3=1{,}152\) such triples. The Lean proof does not evaluate SHA-256. It contains the
1,152 triples as a table, and derives from this table the bounds, the periodicity and the geometric
statements. A separate script recomputes all 3,456 integers in the table from the formula above. The formal
proof does not depend on this script.

\subsection*{Generic displacements}
The proof of \refto{Proposition}{2} uses only the explicit integers above. The following argument explains
why one can expect small periodic displacements to work. In units of the original cubes, a triangle of the
fine grid has diameter at most \(\delta=\sqrt{3}/4\), while every nonzero vector of \(M\) has length at least
one. The three vertices of a triangle therefore belong to different classes modulo \(M\). If two triangles have
the same three vertex classes, they are translates of each other by \(M\). Indeed, we can move one of them by
a vector of \(M\) so that a pair of corresponding vertices coincides. In each remaining pair, the vertices are
at distance at most \(2\delta<1\) and differ by a vector of \(M\), so they too coincide.

Now take two triangles that are not translates of each other by \(M\). Then some vertex class occurs in only
one of them. If we change the displacement of this class, one triangle moves at this vertex, while its other
two vertices and the other triangle stay fixed. So the two triangles are parallel only if the displacements
satisfy a nontrivial algebraic condition. For two different triangles that are translates of each other by
\(M\), being coplanar is also such a condition, since their common normal can be tilted so that it is no longer
perpendicular to the translation. There are only finitely many boundary triangles, and a finite union of proper
algebraic subsets cannot fill an open box of small displacements.

\section{The attachment homeomorphism}\label{attachment}
Gluing two piecewise linear \(k\)-balls along a common boundary \((k-1)\)-ball gives
another \(k\)-ball \br{RoS}{Cor.~3.16}. For chains we can give an explicit homeomorphism, which is
also used in the formal proof. The same formula covers the tetrahedra of a chain (\(k=3\) below) and the
triangles that form a planar face (\(k=2\)).

Let an old simplex and a new simplex have a common facet with \(k\) vertices. We describe a point of their
union by barycentric coordinates \(a,b,s_1,\ldots,s_k\), where \(a\) belongs to the vertex of the old simplex
opposite the common facet, \(b\) to the corresponding vertex of the new simplex, and at least one of \(a\) and
\(b\) is zero. With \(m=\min_i s_i\) we map the union to the old simplex by the coordinates
\[
   A=a+km/2,\qquad S_i=s_i+b/k-m/2 .
\]
These coordinates are nonnegative and sum to one. For the inverse map, set
\(M_0=\min_i S_i\) and \(t=\min(A/k,M_0)\). Then
\[
 a=A-kt,\qquad b=k(M_0-t),\qquad s_i=S_i-M_0+2t .
\]
If \(A\) and \(S_i\) come from the first map, then \(t=m/2\), and we recover the original coordinates.
Conversely, for arbitrary barycentric coordinates \(A,S_i\) these formulas give nonnegative numbers with sum
one and \(ab=0\), and the first map takes them back to \(A,S_i\). Both maps are continuous, so they are
inverse homeomorphisms.

On the part of the old simplex that is shared with earlier simplices of the chain we have \(b=m=0\), so the map
is the identity there and can be extended by the identity to the earlier simplices. If we remove the attached
simplices one after the other in reverse order, we obtain a homeomorphism from the whole union to a single
simplex, which is a ball.

\clearpage
\section*{Formal verification}
\fontsize{11.25}{14.15}\selectfont\setlength{\parskip}{5.4pt}
\phantomsection\label{formal}\addcontentsline{toc}{section}{Formal verification}
We used Lean~4.24.0 \bs{Le} with mathlib \bs{Ma} to verify the results listed below.
The Lean kernel evaluates the finite checks. The only axioms used are \code{propext},
\code{Classical.choice} and \code{Quot.sound}. All declarations are in the \code{Fedorov}
namespace.

\ctr{\tbl\renewcommand{\arraystretch}{1.1}\begin{tabular*}{.985\linewidth}{@{\extracolsep{\fill}}ll@{}}
\hd{Declaration}&\hd{Content}\\ \midrule
\code{theorem1}&\refto{Theorem}{1} and the absence of a translated pairing for \(K\)\\
\code{Pairing.mates}&The matching of faces in a translated pairing, \sect{paired}\\
\code{Tricube.result}&The example with three cubes, \sect{paired}\\
\code{ArcGrouping.lemma1}&\refto{Lemma}{1}\\
\code{cube\_pathwidth}&The pathwidth of the cube, \sect{cube}\\
\code{lemma2}&\refto{Lemma}{2}\\
\code{model\_incidence}&The facets at the edges and vertices of the five models\\
\code{proposition1}&\refto{Proposition}{1}\\
\code{Block.five\_neighbors}&The five contact vectors, \sect{triangles}\\
\code{proposition2}&\refto{Proposition}{2}\\
\code{Semi.class\_counts}&The numbers of pairs in \refto{Table}{5}\\
\code{Semi.twenty\_pairs}&A pairing with exactly twenty pairs, \sect{sharp}\\
\code{Hinge.attach}&The homeomorphism in \app{attachment}\\
\bottomrule
\end{tabular*}}
\vspace{3pt}

\intro{Correspondence with the text}For \refto{Theorem}{1} and \refto{Proposition}{1}, the formal
obstruction is stronger than the one stated. The predicate \code{FedorovIncidences} requires a
labelling of whole faces and a family of edge arcs with the prescribed endpoints and incidences.
Faces with a common label may form a disconnected set. Lean rules out even this weaker structure
and hence any boundary homeomorphism carrying the facets of a model onto unions of whole faces.

In \refto{Lemma}{1}, finiteness of the edge graph and the required facet incidences are hypotheses.
Lean verifies both for the five models. Each listed facet plane supports the polytope at three
noncollinear points. For a pair of distinct candidate vertices \(a,b\) that lie in fewer than
two common listed facets, Lean finds points \(c,d\) in the polytope with
\((a+b)/2=(c+d)/2\) and \(c\) off the line through \(a,b\). Thus \([a,b]\) cannot be an edge.

For \refto{Lemma}{2}, Lean uses explicit lists of vertices for the eight branch sets in
\refto{Table}{3}. An integer vector \(w\) certifies an edge \([a,b]\) if the linear functional
\(x\mapsto w\cdot x\) attains its maximum over the generator sums only at \(a\) and \(b\).
A unique maximizer certifies a vertex. Lean then checks that the lists are disjoint, that each vertex of a list except
the last is joined by an edge to a later one, and that the twelve pairs of neighbouring branch sets are joined
by edges.

In \sect{cross} the vectors in \refto{Table}{5} are multiplied by four. To distinguish the
normal directions, Lean checks a left inverse \(b(\kappa(n_i))=i\) on the 1,184 pairs. For
\sect{sharp}, Lean checks each translation class separately. The lower corner of every source
square after the first lies on an earlier square in that class.

The formalization omits Fedorov's classification, the rhombic example, the historical
discussion and the generic displacement argument in \app{coordinates}. The results have
not been independently reviewed.

\intro{Use of AI tools}The research, the programs and a draft of this paper were developed with the assistance
of AI models, and the main AI contributions to the original proof came from GPT-6.2 Astra. AI assistance was
also used for the Lean formalization and for this revision. The author is responsible for the content.

\intro{Data availability}The \href{https://zenodo.org/records/25617014}{accompanying archive} contains the Lean project, verification scripts,
data for \refto{Table}{5} and source files for this paper. The README gives build instructions.

\clearpage
\section*{References}
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\fontsize{9.6}{11.3}\selectfont\setlength{\parskip}{3.1pt}\tolerance=3000 \emergencystretch=3em
\entry{Al}{A. D. Alexandrov. \emph{Convex Polyhedra}. Springer Monographs in Mathematics, Springer, 2005.
\doi{10.1007/b137434}}
\entry{BN}{D. Beauquier and M. Nivat. On translating one polyomino to tile the plane.
\emph{Discrete Comput. Geom.} \textbf{6} (1991), 575--592. \doi{10.1007/BF02574705}}
\entry{Bo}{H. L. Bodlaender. A partial \(k\)-arboretum of graphs with bounded treewidth.
\emph{Theoret. Comput. Sci.} \textbf{209} (1998), 1--45. \doi{10.1016/S0304-3975(97)00228-4}}
\entry{CK}{L. S. Chandran and T. Kavitha. The treewidth and pathwidth of hypercubes.
\emph{Discrete Math.} \textbf{306} (2006), 359--365. \doi{10.1016/j.disc.2005.12.011}}
\entry{F}{E. S. Fedorov. \emph{Nachala ucheniya o figurakh} [Elements of the theory of figures], in Russian.
St. Petersburg, 1885. Reprinted by the Academy of Sciences of the USSR, 1953.}
\entry{FF}{A. C. Ferro and M. A. Fortes. A new family of trivalent space-filling parallelohedra.
\emph{Z. Kristallogr.} \textbf{173} (1985), 41--57. \doi{10.1524/zkri.1985.173.1-2.41}}
\entry{Fr}{H. Freudenthal. Simplizialzerlegungen von beschränkter Flachheit.
\emph{Ann. of Math.} (2) \textbf{43} (1942), 580--582. \doi{10.2307/1968813}}
\entry{G1}{B. Grünbaum. The Bilinski dodecahedron and assorted parallelohedra, zonohedra,
monohedra, isozonohedra, and otherhedra. \emph{Math. Intelligencer} \textbf{32}(4) (2010), 5--15.
\doi{10.1007/s00283-010-9138-7}}
\entry{G2}{B. Grünbaum. Tilings by some nonconvex parallelohedra.
\emph{Geombinatorics} \textbf{19} (2010), 100--107.
\href{https://faculty.washington.edu/moishe/branko/BG283\%20Tiling\%20nonconvex\%20parallelohedron.pdf}{Author's copy at
faculty.washington.edu/moishe/branko}}
\entry{GV1}{I. Gambini and L. Vuillon. How many faces can the polycubes of lattice tilings by
translation of \(\R^3\) have? \emph{Electron. J. Combin.} \textbf{18} (2011), P199. \doi{10.37236/686}}
\entry{GV2}{I. Gambini and L. Vuillon. Tiling the space by polycube analogues of Fedorov's
polyhedra. \emph{Fund. Inform.} \textbf{146} (2016), 197--209. \doi{10.3233/FI-2016-1381}}
\entry{KM}{K. Knauer and T. Marc. On tope graphs of complexes of oriented matroids.
\emph{Discrete Comput. Geom.} \textbf{63} (2020), 377--417. \doi{10.1007/s00454-019-00111-z}}
\entry{Ku}{H. W. Kuhn. Some combinatorial lemmas in topology.
\emph{IBM J. Res. Dev.} \textbf{4} (1960), 518--524. \mbox{\doi{10.1147/rd.45.0518}}}
\entry{La}{H. Lalvani. \emph{Building systems with non-regular polyhedra based on subdivisions of zonohedra}.
US Patent 5,623,790, 29 April 1997.
\href{https://patents.justia.com/patent/5623790}{\nolinkurl{patents.justia.com/patent/5623790}}}
\entry{Le}{L. de Moura and S. Ullrich. The Lean 4 theorem prover and programming language.
\emph{Automated Deduction -- CADE 28}, Springer, 2021, 625--635. \doi{10.1007/978-3-030-79876-5_37}}
\entry{Ma}{The mathlib Community. The Lean mathematical library. \emph{Certified Programs and
Proofs -- CPP 2020}, ACM, 2020, 367--381. \doi{10.1145/3372885.3373824}}
\entry{Mc}{P. McMullen. Convex bodies which tile space by translation. \emph{Mathematika} \textbf{27} (1980),
113--121. \doi{10.1112/S0025579300010007}}
\entry{OK}{M. O'Keeffe. 4-connected nets of packings of non-convex parallelohedra and related simple
polyhedra. \emph{Z. Kristallogr.} \textbf{214} (1999), 438--442. \doi{10.1524/zkri.1999.214.8.438}}
\entry{RL}{S. Ranganathan and E. A. Lord. Parallelohedra and topological transitions in cellular
structures. \emph{Phil. Mag. Lett.} \textbf{88} (2008), 703--713. \doi{10.1080/09500830802112173}}
\entry{RS}{N. Robertson and P. D. Seymour. Graph minors. I. Excluding a forest.
\emph{J. Combin. Theory Ser. B} \textbf{35} (1983), 39--61. \doi{10.1016/0095-8956(83)90079-5}}
\entry{RoS}{C. P. Rourke and B. J. Sanderson. \emph{Introduction to Piecewise-Linear Topology}. Springer, 1972.
\doi{10.1007/978-3-642-81735-9}}
\entry{SH}{National Institute of Standards and Technology. \emph{Secure Hash Standard}.
FIPS PUB 180-4, 2015. \doi{10.6028/NIST.FIPS.180-4}}
\entry{Sm}{C. S. Smith. Further notes on the shape of metal grains: space-filling polyhedra with unlimited
sharing of corners and faces. \emph{Acta Metall.} \textbf{1} (1953), 295--300.
\doi{10.1016/0001-6160(53)90102-3}}
{\raggedright\entry{SS}{S. K. Stein and S. Szabó. \emph{Algebra and Tiling: Homomorphisms in the Service of
Geometry}. Carus Mathematical Monographs 25, Mathematical Association of America, 1994.
\mbox{\doi{10.5948/UPO9781614440246}}}}
\entry{St}{S. K. Stein. Factoring by subsets. \emph{Pacific J. Math.} \textbf{22} (1967), 523--541.
\doi{10.2140/pjm.1967.22.523}}
\entry{ST}{M. Senechal and J. E. Taylor. Parallelohedra, old and new.
\emph{Acta Crystallogr. A} \textbf{79} (2023), 273--279. \doi{10.1107/S2053273323001444}}
\entry{Ve}{B. A. Venkov. On a class of Euclidean polyhedra, in Russian. \emph{Vestnik Leningrad. Univ. Ser. Mat.
Fiz. Him.} \textbf{9} (1954), no.~2, 11--31.}
\entry{Zi}{G. M. Ziegler. \emph{Lectures on Polytopes}. Graduate Texts in Mathematics 152, Springer, 1995.
\doi{10.1007/978-1-4613-8431-1}}
\endgroup
\end{document}